\documentclass[10pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage[hyphens]{url}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}

\hypersetup{
 colorlinks,
 linkcolor={teal},
 citecolor={teal},
 urlcolor={teal},
 pdfauthor={Junnosuke Koizumi},
 pdftitle={Short proofs of the strict A\textonesuperior-invariance theorems of Voevodsky and Morel},
 pdfsubject={Nisnevich cohomology of homotopy invariant sheaves},
 pdfkeywords={Nisnevich cohomology, purity, strict A1-invariance, sheaves with transfers}
}

\calclayout

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\numberwithin{equation}{section}

\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Cor}{Cor}
\newcommand{\Sm}{\mathrm{Sm}}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\OO}{\mathcal O}
\newcommand{\RG}{R\Gamma}
\newcommand{\xto}{\xrightarrow{\sim}}
\newcommand{\Iref}[1]{\hyperlink{assertion:I}{$(\mathrm I_{#1})$}}
\newcommand{\stag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{Tag~#1}}

\title[Short proofs of strict $\mathbb{A}^1$-invariance]
{Short proofs of the strict $\mathbb{A}^1$-invariance theorems of Voevodsky and Morel}
\author[J. Koizumi]{Junnosuke Koizumi}
\address{RIKEN iTHEMS, Wako, Saitama 351-0198, Japan}
\email{junnosuke.koizumi@riken.jp}
\date{}

\begin{document}
\begin{abstract}
Over a perfect field, we give short, unified proofs of strict
$\mathbb{A}^1$-invariance and cohomological purity for Nisnevich
sheafifications of $\mathbb{A}^1$-invariant presheaves with transfers
and for strongly $\mathbb{A}^1$-invariant Nisnevich sheaves of abelian
groups. This recovers the theorems of Voevodsky and Morel without using
standard triples, Gersten or Rost--Schmid complexes, or Gabber's
presentation lemma.
\end{abstract}
\maketitle
\enlargethispage{4pt}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $k$ be a perfect field and let $\Sm_k$ be the category of smooth
separated $k$-schemes of finite type. Unless stated otherwise, all
sheaves and cohomology groups are taken with respect to the Nisnevich
topology. A Nisnevich sheaf of abelian groups $F$ on $\Sm_k$ is called
\emph{$\A^1$-invariant}, \emph{strongly $\A^1$-invariant}, or
\emph{strictly $\A^1$-invariant} if, for every $X\in\Sm_k$, pullback
along the projection $\A^1_X\to X$ is an isomorphism
\[
 H^q(X,F)\longrightarrow H^q(\A^1_X,F)
\]
for $q=0$, for $q=0,1$, or for all $q\geq 0$, respectively.

Strict $\A^1$-invariance is a foundational property in both Voevodsky's
theory of motives and Morel--Voevodsky's $\A^1$-homotopy theory
\cite{MV}. In the presence of transfers, Voevodsky
\cite[Theorem~5.6]{Voe} (see also \cite[Theorem~24.1]{MVW}) proved that
the Nisnevich sheafification of an $\A^1$-invariant presheaf with
transfers over $k$ is strictly $\A^1$-invariant. Consequently, a complex
of Nisnevich sheaves with transfers is $\A^1$-local if and only if its
cohomology sheaves are $\A^1$-invariant, which underlies the
construction of $\mathrm{DM}^{\mathrm{eff}}_-(k)$ for bounded-above
complexes \cite[\S3.1]{VoeDM} (see also \cite[Proposition~14.8]{MVW})
and extends to unbounded complexes by \cite[Theorem~5.1]{Deg}. Without
transfers, $\A^1$-invariance alone no longer
suffices, but Morel \cite[Theorem~5.46]{Mor} (see also
\cite[Theorem~6.10]{Bac}) proved that every strongly $\A^1$-invariant
Nisnevich sheaf of abelian groups is strictly $\A^1$-invariant; in
particular, the higher $\A^1$-homotopy sheaves
$\underline{\pi}_i^{\A^1}(\mathcal{X})$ ($i\geq 2$) of a pointed motivic
space $\mathcal{X}$ are strictly $\A^1$-invariant
\cite[Corollary~6.2]{Mor}.

The classical proofs of these results rely on quite different
machinery: standard triples in Voevodsky's proof \cite{Voe,MVW}, and
Rost--Schmid or Gersten complexes together with Gabber's presentation
lemma in Morel's approach \cite{Mor,Bac}. Here we give a short, unified
proof of both theorems.

\begin{theoremA}[Voevodsky]
Let $P$ be an $\A^1$-invariant presheaf with transfers on $\Sm_k$.
Then its Nisnevich sheafification $P_{\mathrm{Nis}}$ is strictly
$\A^1$-invariant.
\end{theoremA}

\begin{theoremB}[Morel]
Every strongly $\A^1$-invariant Nisnevich sheaf of abelian groups on
$\Sm_k$ is strictly $\A^1$-invariant.
\end{theoremB}

Our argument simultaneously establishes \emph{cohomological purity} for
every strictly $\A^1$-invariant Nisnevich sheaf of abelian groups $F$ on
$\Sm_k$. Define the \emph{contraction} $F_{-1}$ by
\[
 F_{-1}(X)=\ker\bigl(1^*\colon F(\Gm\times X)\longrightarrow F(X)\bigr)
 \simeq F(\Gm\times X)/F(X),
\]
so that evaluation at $1$ gives $F(\Gm\times X)=F(X)\oplus F_{-1}(X)$,
and set $F_0=F$ and $F_{-r-1}=(F_{-r})_{-1}$ for $r\geq 0$. For any
point $x$ of codimension $c$ in $X\in\Sm_k$, a choice of henselian local
coordinates at $x$ induces an equivalence
\begin{equation}\label{eq:point}
 \RG_x(X,F)\simeq F_{-c}(\kappa(x))[-c],
\end{equation}
where $\RG_x(X,F)$ denotes the Nisnevich cohomology complex of
$\Spec\OO_{X,x}$ with support in its closed point; explicitly,
$H^q_x(X,F)=0$ for $q\neq c$ and $H^c_x(X,F)\simeq F_{-c}(\kappa(x))$.
Without transfers, this equivalence may depend on the chosen
coordinates, becoming canonical after twisting by the determinant of the
normal space at $x$ \cite[Lemma~4.13]{Bac}.

Both Theorems~A and~B, together with purity, are deduced from a general
criterion for strict $\A^1$-invariance. For a finitely generated field
extension $K/k$ and $e\geq 0$, let $B=K\{x_1,\ldots,x_e\}$ be the
henselization of $K[x_1,\ldots,x_e]$ at the origin (with $B=K$ for
$e=0$), put $L=\A^1_B$, and let $D\subset L$ be the zero section when
$e>0$ and any closed point when $e=0$. We say that $F$ satisfies the
\emph{principal parts condition} \eqref{eq:pp} (Definition~\ref{def:pp})
if for every such pair $(L,D)$ the localization boundary
\[
 F(L\setminus D)\longrightarrow H^1_D(L,F)
\]
is surjective, or equivalently, if the map $H^1_D(L,F)\to H^1(L,F)$
forgetting supports is zero. If $W$ denotes the henselization of $L$ at
the closed point of $D$, excision identifies $H^1_D(L,F)$ with
$F(W\setminus D)/F(W)$, so \eqref{eq:pp} asks that every section on
$W\setminus D$ extend to $L\setminus D$ modulo sections on $W$.

\begin{theoremC}[Theorem~\ref{thm:criterion} and Proposition~\ref{prop:purity}]
Let $F$ be an $\A^1$-invariant Nisnevich sheaf of abelian groups on
$\Sm_k$. Then $F$ is strictly $\A^1$-invariant if and only if $F$
satisfies \eqref{eq:pp}. In this case every contraction $F_{-r}$ is
strictly $\A^1$-invariant and $F$ satisfies purity \eqref{eq:point}.
\end{theoremC}

Let us outline the proofs. After collecting preliminaries on essentially
smooth schemes in Section~\ref{sec:prelim}, we prove the equivalence in
Theorem~C in Section~\ref{sec:induction}. Following
\cite[Theorem~24.2 and Proposition~24.3]{MVW}, we induct on the
dimension of a henselian local base. The key step is to use
\eqref{eq:pp} and the inductive hypothesis to split restriction from
$\A^1_Y$ to $\Gm\times Y$ in the derived $\infty$-category of sheaves on
$Y_{\mathrm{Nis}}$ (Lemma~\ref{lem:split}), which handles all
cohomological degrees at once without transfers. Once strict
$\A^1$-invariance is known, the complementary summand $F_{-1}|_Y$ in
this splitting yields strict $\A^1$-invariance of contractions and
purity in Section~\ref{sec:purity}. For a strongly $\A^1$-invariant
sheaf $F$, condition \eqref{eq:pp} is immediate because
$H^1(\A^1_B,F)\simeq H^1(\Spec B,F)=0$ over the henselian local ring
$B$, giving Theorem~B.

To deduce Theorem~A, we prove an excision exact sequence for an
$\A^1$-invariant presheaf with transfers $P$ along any divisor $D$ on
$L=\A^1_B$ defined by a nonconstant monic polynomial
(Proposition~\ref{prop:line-excision} in Section~\ref{sec:transfers}),
showing that henselization along $D$ preserves the kernel and cokernel
of $P(L)\to P(L\setminus D)$. Avoiding standard triples
\cite[Theorem~21.6]{MVW}, we construct a finite flat map agreeing with a
given \'etale map along $D$ to first order (Lemma~\ref{lem:finite-flat})
and use a polynomial homotopy to split off the diagonal from the
composite of pullback and transfer. In Section~\ref{sec:sheafification},
the kernel assertion gives generic injectivity of $P_{\mathrm{Nis}}$,
excision for $P$ implies $\A^1$-invariance of $P_{\mathrm{Nis}}$, and
the cokernel assertion for $P_{\mathrm{Nis}}$ gives \eqref{eq:pp}.

Finally, we compare Theorem~C with the axiomatic theorem of Bachmann and
Elmanto \cite[Theorem~5.13]{BE}, which proves strict $\A^1$-invariance
for a class of presheaves on smooth affine schemes closed under
contractions and cohomology presheaves and satisfying injectivity and
excision axioms. For a Nisnevich sheaf, their excision axioms imply
\eqref{eq:pp} \cite[Definitions~5.7, 5.9 and Lemma~5.15]{BE}; Theorem~C
requires only \eqref{eq:pp} on the given $\A^1$-invariant sheaf $F$.

\section{Preliminaries and the principal parts condition}\label{sec:prelim}

Throughout Sections~\ref{sec:prelim}--\ref{sec:purity}, let $F$ be a
Nisnevich sheaf of abelian groups on $\Sm_k$. We work in the derived
$\infty$-categories of abelian groups and of Nisnevich sheaves of
abelian groups, which are stable $\infty$-categories, with cohomological
indexing for shifts. In this section we extend $F$ and its cohomology to
essentially smooth schemes, recall henselian local coordinates, and
introduce the principal parts condition.

\subsection{Essentially smooth schemes and continuity}

By an \emph{essentially smooth} $k$-scheme we mean a noetherian
$k$-scheme $Y$ that admits a presentation $Y=\varprojlim_i Y_i$ as a
cofiltered inverse limit of schemes $Y_i\in\Sm_k$ along affine \'etale
transition maps. Every such scheme $Y$ is separated over $k$, and since
the nonempty fibers of $Y\to Y_i$ are cofiltered limits of finite
\'etale schemes over fields, they are zero-dimensional and
$\dim Y\leq\dim Y_i<\infty$. The class of essentially smooth
$k$-schemes is closed under passing to open subschemes, separated
\'etale schemes of finite type, products with $\A^1$, and localizations
and henselizations at points.

For $Y=\varprojlim_i Y_i$ as above, put $F(Y)=\varinjlim_i F(Y_i)$. By
finite presentation of the $Y_i$, any morphism $\varprojlim_j Y'_j\to Y$
composed with $Y\to Y_i$ factors through some $Y'_j$, uniquely up to
increasing $j$; hence $F(Y)$ is functorial in $Y$ and independent of the
presentation. With separated \'etale $Y$-schemes of finite type as the
objects of the small Nisnevich site $Y_{\mathrm{Nis}}$, the same colimit
formula defines a presheaf $F|_Y$ on $Y_{\mathrm{Nis}}$, which is in
fact a sheaf by the next lemma. We usually omit the restriction symbol
and write $F(B)=F(\Spec B)$.

\begin{lemma}[Continuity]\label{lem:continuity}
Let $Y=\varprojlim_\alpha Y_\alpha$ be a cofiltered inverse limit of
essentially smooth $k$-schemes along affine \'etale transition maps,
with $Y$ essentially smooth over $k$. Every closed subscheme
$Z\subset Y$ descends to some stage and hence to all later stages
$Z_\alpha\subset Y_\alpha$, and for every $q\geq 0$ we have isomorphisms
\[
 \varinjlim_\alpha H^q(Y_\alpha,F)\xto H^q(Y,F),\qquad
 \varinjlim_\alpha H^q_{Z_\alpha}(Y_\alpha,F)\xto H^q_Z(Y,F).
\]
\end{lemma}

\begin{proof}
Closed subschemes, separated \'etale schemes of finite type, and
morphisms between them descend by finite presentation. Since $Y$ is
noetherian, every Nisnevich cover of $Y$ admits a finite refinement, and
any finite Nisnevich cover descends together with a splitting sequence
because the defining filtration by closed subschemes and the sections on
its strata constitute finite data \cite[\S3, Lemma~1.5]{MV}. Thus
$F|_Y$ is a Nisnevich sheaf, and the first isomorphism follows from
continuity of cohomology on sites \cite[\stag{09YN} and
\stag{09YP}]{Stacks}. Passing to the localization sequence gives the
second.
\end{proof}

Since every Nisnevich cover of a henselian local scheme $W$ admits a
section, we have $H^q(W,F)=0$ for all $q>0$. We next record excision
along a henselian local closed subscheme.

\begin{lemma}[Excision]\label{lem:excision}
Let $L$ be an essentially smooth $k$-scheme and let $D\subset L$ be a
henselian local closed subscheme with closed point $o$. Write
$L_o^h=\Spec\OO^h_{L,o}$. Then restriction induces an equivalence
\[
 \RG_D(L,F)\xto\RG_D(L_o^h,F).
\]
The same holds after restricting to an open subscheme $V\subset L$ or
taking the product with $\A^1$, with supports $D\cap V$ and $\A^1_D$,
respectively.
\end{lemma}

\begin{proof}
Since $D$ is henselian local, any affine \'etale neighborhood
$(U,o')\to(L,o)$ inducing an isomorphism $\kappa(o)\xto\kappa(o')$
admits a section over $D$ through $o'$, whose image is open and closed
in $U\times_L D$ because $U\to L$ is separated and \'etale. Removing the
complementary summand of $U\times_L D$ from $U$ and shrinking to an
affine open neighborhood of $o'$---which still contains the entire
section because $D$ is local---shows that affine \'etale neighborhoods
of $o$ inducing an isomorphism over $D$ are cofinal. For each such
$U$, the elementary Nisnevich square formed by $U\to L$ and
$L\setminus D\hookrightarrow L$ yields an equivalence
$\RG_D(L,F)\xto\RG_D(U,F)$ by Nisnevich descent, and remains an
elementary Nisnevich square after restricting to $V$ or taking the
product with $\A^1$. Passing to the limit via
Lemma~\ref{lem:continuity} completes the proof.
\end{proof}

\subsection{Henselian local coordinates}

For a local ring $B$ with maximal ideal $\mathfrak m_B$, write
$B\{t_1,\ldots,t_n\}$ for the henselization of $B[t_1,\ldots,t_n]$ at
$(\mathfrak m_B,t_1,\ldots,t_n)$. By the universal property of
henselization, for any field $K$ and $e\geq 0$ we have
\begin{equation}\label{eq:iterated-hensel}
 (K\{x_1,\ldots,x_e\})\{t\}\simeq K\{x_1,\ldots,x_e,t\},
\end{equation}
where $K\{x_1,\ldots,x_e\}$ is understood to be $K$ when $e=0$.

\begin{lemma}[Local coordinates]\label{lem:coordinates}
Let $X\in\Sm_k$ and let $x\in X$ be a point of codimension $e$ with
residue field $K$. Then there is a $k$-algebra isomorphism
$\OO^h_{X,x}\simeq K\{x_1,\ldots,x_e\}$.
\end{lemma}

\begin{proof}
See \cite[(0.3)]{Sai} and, for a proof, \cite[Lemma~3.2]{Chen}.
\end{proof}

Since $k$ is perfect, every finitely generated field extension $K/k$
admits a smooth affine model $X_0\in\Sm_k$; thus
$\Spec K\{x_1,\ldots,x_e\}$ is the henselization of $\A^e_{X_0}$ at the
generic point of its zero section, and is therefore essentially smooth
over $k$.

Using Lemma~\ref{lem:coordinates}, we can describe the stalks of higher
direct images along $\A^1$ and $\Gm$ in terms of these rings. Let $Y$ be
an essentially smooth $k$-scheme, let $Q=\A^1$ or $\Gm$, and let
$\pi\colon Q\times Y\to Y$ be the projection. The sheaf $R^q\pi_*F$ on
$Y_{\mathrm{Nis}}$ is the sheafification of
$U\mapsto H^q(Q\times U,F)$ \cite[\stag{072W}]{Stacks}. Given
$U\in Y_{\mathrm{Nis}}$ and $u\in U$, write $U=\varprojlim_i U_i$ with
$U_i\in\Sm_k$ and affine \'etale transition maps, and let $u_i\in U_i$
be the image of $u$. Since any \'etale neighborhood of $u$ together with
its lift of $\Spec\kappa(u)$ descends to some stage (as
$\kappa(u)=\varinjlim_i\kappa(u_i)$), Lemma~\ref{lem:continuity} gives
\begin{equation}\label{eq:stalk}
 (R^q\pi_*F)_{(U,u)}
 \simeq\varinjlim_i H^q(Q_{B_i},F),\qquad B_i=\OO^h_{U_i,u_i}.
\end{equation}
By Lemma~\ref{lem:coordinates}, we have
$B_i\simeq\kappa(u_i)\{x_1,\ldots,x_{e_i}\}$, where
$e_i=\dim\OO_{U_i,u_i}\leq\dim\OO_{U,u}\leq\dim Y$ by flatness of
$U\to U_i$ and \'etaleness of $U\to Y$.

\subsection{Principal parts on the line}

We now formulate the condition governing strict $\A^1$-invariance.

\begin{definition}[Principal parts condition]\label{def:pp}
For a finitely generated field extension $K/k$ and $e\geq 0$, put
\[
 B=K\{x_1,\ldots,x_e\},\qquad L=\A^1_{B,T},
\]
and let $D\subset L$ be the zero section if $e>0$, and any closed point
of $\A^1_K$ if $e=0$. We say that $F$ satisfies the \emph{principal
parts condition} if for every such pair $(L,D)$ the localization
boundary induces an isomorphism
\begin{equation*}\tag{PP}\label{eq:pp}
 F(L\setminus D)/F(L)\xrightarrow[\sim]{\ \partial\ } H^1_D(L,F),
\end{equation*}
where the left-hand side denotes the cokernel of
$F(L)\to F(L\setminus D)$.
\end{definition}

By the localization sequence, the map in \eqref{eq:pp} is always
injective, and it is surjective if and only if the map
$H^1_D(L,F)\to H^1(L,F)$ forgetting supports is zero. Moreover, $D$ is
henselian local in all cases; if $o$ denotes its closed point and
$W=L_o^h$, Lemma~\ref{lem:excision} and the vanishing $H^1(W,F)=0$ yield
\begin{equation}\label{eq:parts-local}
 H^1_D(L,F)\xto H^1_D(W,F)\simeq F(W\setminus D)/F(W).
\end{equation}
Condition~\eqref{eq:pp} therefore requires that every section of $F$ on
$W\setminus D$ extend to $L\setminus D$ up to a section on $W$.

\section{The criterion for strict \texorpdfstring{$\A^1$}{A1}-invariance}\label{sec:induction}

We now prove the equivalence in Theorem~C, from which Theorem~B follows
immediately.

\begin{theorem}\label{thm:criterion}
For an $\A^1$-invariant Nisnevich sheaf of abelian groups $F$ on
$\Sm_k$, the following conditions are equivalent:
\begin{enumerate}
\item $F$ is strongly $\A^1$-invariant;
\item $F$ satisfies \eqref{eq:pp};
\item $F$ is strictly $\A^1$-invariant.
\end{enumerate}
\end{theorem}

The implication $(3)\Rightarrow(1)$ is immediate. For
$(1)\Rightarrow(2)$, let $(L,D)$ be as in Definition~\ref{def:pp}; if
$F$ is strongly $\A^1$-invariant, then Lemma~\ref{lem:continuity} gives
$H^1(L,F)\simeq H^1(\Spec B,F)=0$ because $B$ is henselian local, so
\eqref{eq:pp} holds by localization.

For $(2)\Rightarrow(3)$, assume \eqref{eq:pp}; we establish the
following assertion by induction on $d\geq 0$:

\smallskip
\noindent\hypertarget{assertion:I}{$(\mathrm I_d)$}\enspace
For every essentially smooth $k$-scheme $Y$ with $\dim Y\leq d$, the
projection $p\colon\A^1_Y\to Y$ induces an equivalence
\[
 F|_Y\xto Rp_*(F|_{\A^1_Y})
\]
in the derived $\infty$-category of sheaves on $Y_{\mathrm{Nis}}$ (and
hence $\RG(Y,F)\xto\RG(\A^1_Y,F)$ upon applying $\RG(Y,-)$).

\subsection{Reduction to the zero section}\label{sec:reduction}

Fix $d\geq 0$ and assume \Iref{m} for all $0\leq m<d$. In degree zero,
$F|_Y\xto p_*(F|_{\A^1_Y})$ holds by $\A^1$-invariance of $F$ and
continuity. In positive degrees, the stalk formula \eqref{eq:stalk}
reduces \Iref{d} to the vanishing of $H^q(\A^1_B,F)$ for $q>0$,
where $B=K\{x_1,\ldots,x_e\}$ with $K/k$ finitely generated and
$e\leq d$. When $e<d$, this vanishing already follows from \Iref{e}
because $B$ is henselian local. It therefore remains to show that
\[
 H^q(\A^1_Y,F)=0\qquad(q>0),\qquad Y=\Spec K\{x_1,\ldots,x_d\}.
\]

\smallskip
\noindent\emph{The case $d=0$.}
Here $Y=\Spec K$. Any class in $H^q(\A^1_K,F)$ ($q>0$) vanishes at the
generic point of $\A^1_K$, and hence away from a finite set of closed
points by Lemma~\ref{lem:continuity}. By localization and additivity of
supports, it is a sum of images of classes in $H^q_z(\A^1_K,F)$ for
closed points $z\in\A^1_K$. For $q=1$, each such image in
$H^1(\A^1_K,F)$ vanishes by \eqref{eq:pp}. For $q\geq 2$, excision and
localization give $H^q_z(\A^1_K,F)=0$ directly, since the punctured
henselization of $\A^1_K$ at $z$ is the spectrum of a field.

\smallskip
\noindent\emph{The case $d>0$.}
Denote by $u$ the coordinate on $\A^1_Y$ and put $t=x_d$, so that the
divisor $D=V(t)\subset Y$ satisfies
\[
 D\simeq\Spec K\{x_1,\ldots,x_{d-1}\},\qquad D_u=\A^1_{D,u}.
\]
Let $\alpha\in H^q(\A^1_{Y,u},F)$ with $q>0$. Its pullback $0_u^*\alpha$
along the zero section vanishes because $Y$ is henselian local. Since
the open subscheme $Y[1/t]$ misses the closed point of $Y$, we have
$\dim Y[1/t]<d$, so $0_u^*$ is an isomorphism over $Y[1/t]$ by
\Iref{d-1}. Thus $\alpha$ restricts to zero on $\A^1_{Y[1/t],u}$ and
lifts by localization to a class supported on $D_u$.

We now interchange the roles of $u$ and $t$, viewing $t$ as the affine
line coordinate over $D_u$. By \eqref{eq:iterated-hensel}, $Y$ is the
henselization of $\A^1_{D,t}$ at the closed point of its zero section,
so applying Lemma~\ref{lem:excision} to $D\subset\A^1_{D,t}$ after
taking the product with $\A^1_u$ gives
\[
 H^q_{D_u\times\{0\}}(\A^1_{D_u,t},F)
 \xto H^q_{D_u}(\A^1_{Y,u},F).
\]
Because pullback commutes with forgetting supports, $\alpha$ vanishes as
soon as the map $H^q_{D_u\times\{0\}}(\A^1_{D_u,t},F)\to
H^q(\A^1_{D_u,t},F)$ is zero. Since $\dim D_u=d$, the localization
sequence reduces \Iref{d} to showing that restriction
\[
 H^q(\A^1_X,F)\longrightarrow H^q(\Gm\times X,F)
\]
is injective for every essentially smooth $k$-scheme $X$ with
$\dim X\leq d$. In Sections~\ref{sec:hyperplane}--\ref{sec:splitting} we
construct a derived splitting of this restriction map using only
\eqref{eq:pp} and \Iref{m} for $m<d$.

\subsection{Removing a coordinate hyperplane}\label{sec:hyperplane}

To compare the cohomology of $\A^1_X$ and $\Gm\times X$ on Nisnevich
stalks, we need the vanishing of cohomology supported on the zero
section $D\subset L=\A^1_{B,t}$ over $B=K\{x_1,\ldots,x_e\}$ ($e\leq d$)
in degrees $i\geq 2$. By excision and localization on $W=\Spec B\{t\}$,
this group is $H^{i-1}(W[1/t],F)$, which vanishes by the next lemma
(compare \cite[Lemmas~4.16--4.17]{Bac} in dimension two, and
\cite[Theorem~8.1]{Sai} for a related vanishing theorem for reciprocity
sheaves).

\begin{lemma}\label{lem:puncture}
Let $d\geq 0$ and suppose \Iref{m} holds for all $0\leq m<d$. For any
finitely generated field extension $K/k$, put
$W=\Spec K\{x_1,\ldots,x_d,t\}$. Then
\[
 H^q(W[1/t],F)=0\qquad(q>0).
\]
\end{lemma}

\begin{proof}
When $d=0$, inverting $t$ in the discrete valuation ring $K\{t\}$ yields
a field, so $H^q(W[1/t],F)=0$ for $q>0$.

Assume $d>0$, write $x=(x_1,\ldots,x_{d-1})$ and $y=x_d$, and set
\[
 S=\Spec K\{x,t\},\qquad V=S[1/t].
\]
By \eqref{eq:iterated-hensel}, $W$ is the henselization of $\A^1_{S,y}$
at the origin. Given $\alpha\in H^q(W[1/t],F)$ with $q>0$, we will
change coordinates so that $\alpha$ extends to a class on $\A^1_V$
supported away from the section $y=1$.

\smallskip
\noindent\emph{Finding a finite support.}
Since $\OO(W)$ is a regular local domain and a filtered colimit of
\'etale $K[x,y,t]$-algebras, the generic fiber of $W\to\A^{d+1}_K$ is
the spectrum of a domain algebraic over $K(x,y,t)$, hence of a field.
Thus $\alpha$ vanishes on this generic fiber and, by
Lemma~\ref{lem:continuity}, away from the zero locus of some nonzero
polynomial $g\in K[x,y,t]$. Dividing out powers of $t$, we may assume
$g(x,y,0)\neq 0$.

Choose an integer $M>\max(1,\deg g)$ and pull back both $g$ and $\alpha$
along the $K$-automorphism fixing $y$ and $t$ and sending
\[
 x_i\longmapsto x_i+y^{M^i}\qquad(1\leq i<d),
\]
which preserves the origin. Upon setting $x=0$, each monomial
$y^{a_0}x_1^{a_1}\cdots x_{d-1}^{a_{d-1}}$ appearing in $g(x,y,0)$ maps
to $y^{a_0+a_1M+\cdots+a_{d-1}M^{d-1}}$. Since every $a_i<M$, distinct
monomials yield distinct powers of $y$, so $g(0,y,0)\neq 0$ in the new
coordinates.

If $g$ is a unit at the origin, then $\alpha=0$. Otherwise, write
$g(0,y,0)=y^m a(y)$ with $m>0$ and $a(0)\neq 0$. Because $y^m$ and
$a(y)$ are coprime in $K[y]$, Hensel's lemma
\cite[\stag{04GG}(6)]{Stacks} produces a factorization $g=fh$ in
$\OO(S)[y]$ with $\overline f=y^m$, $\deg f=m$, and $\overline h=a$;
rescaling by the unit leading coefficient of $f$, we may take $f$ monic.

\smallskip
\noindent\emph{Excision.}
The closed subscheme $Z=V(f)\subset\A^1_S$ is finite over the henselian
local scheme $S$ and its closed fiber is supported at the origin, so $Z$
is henselian local. Since $h$ is a unit on $W$, localization lifts
$\alpha$ to a class supported on $Z_V=Z\times_S V$. Applying
Lemma~\ref{lem:excision} to $Z\subset\A^1_S$ after restricting to the
open subscheme $\A^1_V\subset\A^1_S$ gives
\[
 H^q_{Z_V}(\A^1_V,F)\xto H^q_{Z_V}(W[1/t],F).
\]
Forgetting supports on the left produces a class
$\beta\in H^q(\A^1_V,F)$ restricting to $\alpha$ on $W[1/t]$. Because
$y-1$ is a unit on $Z$, the subscheme $Z_V$ misses the section $y=1$,
so $1^*\beta=0$. Finally, $V$ misses the closed point of $S$, whence
$\dim V<d$; by \Iref{d-1}, pullback $H^q(V,F)\to H^q(\A^1_V,F)$ is an
isomorphism with inverse $1^*$, so $\beta=0$ and therefore $\alpha=0$.
\end{proof}

\subsection{Splitting restriction to the punctured line}\label{sec:splitting}

For an essentially smooth $k$-scheme $Y$, let $p\colon\A^1_Y\to Y$ and
$r\colon\Gm\times Y\to Y$ be the projections. Consider the morphism in
the derived $\infty$-category of sheaves on $Y_{\mathrm{Nis}}$
\begin{equation}\label{eq:split}
 Rp_*F\oplus F_{-1}|_Y\longrightarrow Rr_*F
\end{equation}
whose first component is restriction and whose second component is the
composite $F_{-1}|_Y\hookrightarrow r_*F\to Rr_*F$ defined via
$F_{-1}=\ker(1^*)$.

\begin{lemma}\label{lem:split}
Let $F$ be $\A^1$-invariant and satisfy \eqref{eq:pp}, and suppose
\Iref{m} holds for all $0\leq m<d$. Then \eqref{eq:split} is an
equivalence for every essentially smooth $k$-scheme $Y$ with
$\dim Y\leq d$. In particular, restriction
$H^q(\A^1_Y,F)\to H^q(\Gm\times Y,F)$ is split injective for all
$q\geq 0$.
\end{lemma}

\begin{proof}
On $0$th cohomology sheaves, $\A^1$-invariance and continuity give
$p_*F=F|_Y$, and \eqref{eq:split} reduces to the decomposition
$r_*F=F|_Y\oplus F_{-1}|_Y$ induced by evaluation at $1$.

For $q>0$, we check that $R^qp_*F\to R^qr_*F$ is an isomorphism on
stalks. By \eqref{eq:stalk}, it suffices to show that restriction
\[
 H^q(L,F)\longrightarrow H^q(L\setminus D,F)
\]
is an isomorphism for $L=\A^1_{B,t}$ with $B=K\{x_1,\ldots,x_e\}$
($e\leq d$) and $D\subset L$ the zero section. Put $W=\Spec B\{t\}$. For
$i\geq 2$, Lemma~\ref{lem:excision}, localization on $W$, and
Lemma~\ref{lem:puncture} (applied with $e$ in place of $d$, which uses
only \Iref{m} for $m<e\leq d$) yield
\[
 H^i_D(L,F)\simeq H^i_D(W,F)\simeq H^{i-1}(W[1/t],F)=0,
\]
while in degree one the map $H^1_D(L,F)\to H^1(L,F)$ vanishes by
\eqref{eq:pp}. The long exact localization sequence therefore gives the
desired isomorphism for all $q>0$.

Finally, applying $\RG(Y,-)$ to \eqref{eq:split} identifies restriction
with the inclusion of the first summand.
\end{proof}

Applying Lemma~\ref{lem:split} to $Y=D_u$ supplies the injectivity
required in Section~\ref{sec:reduction}, completing the inductive proof
of Theorem~\ref{thm:criterion}. In particular, the implication
$(1)\Rightarrow(3)$ yields Theorem~B.

\section{Contractions and purity}\label{sec:purity}

With Theorem~\ref{thm:criterion} in hand, the equivalence
\eqref{eq:split} holds over essentially smooth schemes of arbitrary
dimension. Its second summand yields both the strict $\A^1$-invariance
of contractions and cohomological purity, completing the proof of
Theorem~C.

\begin{proposition}\label{prop:purity}
Let $F$ be a strictly $\A^1$-invariant Nisnevich sheaf of abelian groups
on $\Sm_k$. Then every contraction $F_{-r}$ is strictly $\A^1$-invariant,
and for any closed subscheme $A$ of an essentially smooth $k$-scheme $Y$
the localization boundary induces an equivalence
\begin{equation}\label{eq:zero}
 \RG_A(Y,F_{-1})[-1]\xto\RG_{A\times\{0\}}(\A^1_Y,F).
\end{equation}
In particular, $F$ satisfies purity \eqref{eq:point}.
\end{proposition}

\begin{proof}
Keep the projections $p\colon\A^1_Y\to Y$ and $r\colon\Gm\times Y\to Y$
from Section~\ref{sec:splitting}. Since $F$ is strictly $\A^1$-invariant,
Theorem~\ref{thm:criterion} implies that $F$ satisfies \eqref{eq:pp} and
that both $F|_Y\xto Rp_*F$ and \eqref{eq:split} hold in all dimensions,
whence $(F\oplus F_{-1})|_Y=r_*F\xto Rr_*F$. The resulting isomorphism
\[
 H^q(Y,F\oplus F_{-1})\xto H^q(\Gm\times Y,F)
\]
is natural in $Y$, being given by pullback along $r$ composed with the
adjunction counit $r^{-1}r_*F\to F$. Since the right-hand side is
$\A^1$-invariant in $Y$ by strict $\A^1$-invariance of $F$, the direct
summand $F_{-1}$ is strictly $\A^1$-invariant, and iterating gives strict
$\A^1$-invariance of $F_{-r}$ for all $r\geq 0$.

Next, let $s\colon Y\to L=\A^1_Y$ be the zero section and
$U=L\setminus s(Y)$. In the localization fiber sequence
\[
 \RG_{s(Y)}(L,F)\longrightarrow\RG(L,F)
 \xrightarrow{\ \rho\ }\RG(U,F),
\]
applying $\RG(Y,-)$ to \eqref{eq:split} identifies $\rho$ with the
inclusion of the first summand into $\RG(L,F)\oplus\RG(Y,F_{-1})$. This
identifies $\RG(Y,F_{-1})$ with the cofiber of $\rho$, so the
localization boundary induces an equivalence
\[
 \RG(Y,F_{-1})\xto\RG_{s(Y)}(L,F)[1].
\]
Both the splitting \eqref{eq:split} and the localization fiber sequence
are natural with respect to open immersions in $Y$. Taking fibers of
restriction from $Y$ to $Y\setminus A$ therefore induces an equivalence
from $\RG_A(Y,F_{-1})$ to the fiber of
$\RG_{s(Y)}(L,F)[1]\to\RG_{s(Y\setminus A)}(\A^1_{Y\setminus A},F)[1]$.
Since $\A^1_{Y\setminus A}$ is an open neighborhood of
$s(Y)\setminus s(A)$ in $L\setminus s(A)$, excision and the localization
fiber sequence for $s(A)\subset s(Y)$ identify this fiber with
$\RG_{s(A)}(L,F)[1]$, and shifting by $[-1]$ gives \eqref{eq:zero}.

Finally, for a point $x$ of codimension $c$ in $X\in\Sm_k$ with residue
field $K=\kappa(x)$, Lemma~\ref{lem:excision} and
Lemma~\ref{lem:coordinates} identify $\RG_x(X,F)$ with
$\RG_{\{0\}}(\A^c_K,F)$ via the henselizations at $x$ and at the origin.
Applying \eqref{eq:zero} one coordinate at a time yields
\[
 \RG_{\{0\}}(\A^c_K,F)\simeq\RG(\Spec K,F_{-c})[-c]
 \simeq F_{-c}(K)[-c].\qedhere
\]
\end{proof}

\section{Excision on the affine line}\label{sec:transfers}

We now turn to Theorem~A. Throughout this section, let $P$ be an
$\A^1$-invariant presheaf with transfers on $\Sm_k$, that is, a
contravariant additive functor from the category $\Cor_k$ of finite
correspondences to abelian groups satisfying $P(X)\xto P(\A^1_X)$ for
every $X\in\Sm_k$, extended to essentially smooth $k$-schemes by
filtered colimits as in Section~\ref{sec:prelim}.

Let $B=K\{x_1,\ldots,x_e\}$ and $L=\A^1_{B,T}$ be as in
Definition~\ref{def:pp}, let $D=V(f)\subset L$ for a monic polynomial
$f\in B[T]$ of positive degree, and put
\[
 V=L\setminus D,\qquad W=\coprod_{z\in D\ \mathrm{closed}}L_z^h,
 \qquad W^\circ=W\times_L V.
\]

\begin{proposition}[Excision on the line]\label{prop:line-excision}
The sequence
\[
 0\longrightarrow P(L)\longrightarrow P(V)\oplus P(W)
 \longrightarrow P(W^\circ)\longrightarrow 0
\]
is exact, where $P(L)\to P(V)\oplus P(W)$ is given by restrictions and
$P(V)\oplus P(W)\to P(W^\circ)$ is their difference.
\end{proposition}

Equivalently, restriction along $W\to L$ induces isomorphisms between
the kernels and between the cokernels of $P(L)\to P(V)$ and
$P(W)\to P(W^\circ)$.

\subsection{A finite flat map}

To transfer sections from an \'etale neighborhood of $D$ back to $L$, we
approximate the \'etale map along $D$ to first order by a finite flat
morphism (compare \cite[proof of Theorem~1.2, Step~2]{DHKY}).

\begin{lemma}\label{lem:finite-flat}
Let $\tau\colon U\to L$ be an affine \'etale morphism inducing an
isomorphism $E=\tau^{-1}(D)\xto D$. After shrinking $U$ to an affine open
neighborhood of $E$, there exists a finite flat $B$-morphism
$q\colon U\to L$ that agrees with $\tau$ on $E$ and is \'etale along $E$.
\end{lemma}

\begin{proof}
Write $\tau$ also for the regular function $\tau^*T\in\OO(U)$. Embed $U$
as a closed subscheme of an affine space over $B$ using $\tau$ as one of
the coordinates, and let $C$ be its scheme-theoretic projective closure
over $B$. Because $U$ is schematically dense in $C$, the hyperplane
section $H$ at infinity is an effective Cartier divisor on $C$. Since $E$
is finite over $B$, it is already closed in $C$ and hence disjoint from
$H$; it is an effective Cartier divisor defined on $U$ by $r=f(\tau)$.

We construct $q$ in the form $\tau+1/s$ for a rational function $s$ on
$C$. To ensure that $q$ agrees with $\tau$ to first order along $E$, we
take $s$ with a pole of order $m\geq 2$ along $E$; since $\tau$ has poles
bounded by $H$ at infinity, requiring $s$ to vanish to second order along
$H$ guarantees that both $s$ and $\tau s$ vanish along $H$. Accordingly,
put $\mathcal L_m=\OO_C(mE-2H)$. Because $E\cap H=\varnothing$,
multiplication by $r^m$ gives exact sequences
\[
 0\longrightarrow\mathcal L_{m-1}\longrightarrow\mathcal L_m
 \xrightarrow{\ g/r^m\mapsto g|_E\ }\OO_E\longrightarrow 0.
\]
Since $E$ is affine, the induced maps
$H^1_{\mathrm{Zar}}(C,\mathcal L_{m-1})\to
H^1_{\mathrm{Zar}}(C,\mathcal L_m)$ are surjective. The kernels of the
composites $H^1_{\mathrm{Zar}}(C,\mathcal L_0)\to
H^1_{\mathrm{Zar}}(C,\mathcal L_m)$ form an ascending chain in the
finitely generated $B$-module $H^1_{\mathrm{Zar}}(C,\mathcal L_0)$
\cite[\stag{0B5T}]{Stacks}, so they stabilize and the transition maps
become isomorphisms for large $m$. Fixing such an $m\geq 2$, lift
$1\in\OO(E)$ to $s\in\Gamma(C,\mathcal L_m)$, written $s=g/r^m$ on $U$
with $g|_E=1$.

As global sections of $\OO_C(mE)$, the pair $(1+\tau s,s)$ restricts to
$(1,0)$ along $H$, while on $U$ trivialization by $r^{-m}$ identifies it
with $(r^m+\tau g,g)$, whose components share no common zero because
$g|_E=1$. Hence it defines a $B$-morphism
\[
 [1+\tau s:s]\colon C\longrightarrow\PP^1_B
\]
sending $H$ to $\infty$. The preimage of $L\subset\PP^1_B$ is the
principal open neighborhood $U_g\subset U$ of $E$, and the restricted
morphism
\[
 q=\tau+r^m/g\colon U_g\longrightarrow L
\]
is proper and affine, hence finite. Both $U_g$ and $L$ are smooth over
$B$, and on each fiber over $B$ the morphism $q$ is a finite map between
smooth curves and hence flat, so $q$ is flat by the fiberwise criterion
\cite[\stag{039C}]{Stacks}. Since $m\geq 2$, $q$ agrees with $\tau$ to
first order along $E$ and is therefore \'etale along $E$; replacing $U$
by $U_g$ gives the lemma.
\end{proof}

\subsection{Correspondences on pairs}

For $X,Y\in\Sm_k$, any closed subscheme $C\subset X\times_k Y$ finite
and flat over $X$ defines a correspondence in $\Cor_k(X,Y)$ by its
fundamental cycle. Postcomposing with a graph corresponds to cycle
pushforward, while precomposing with the graph of $X'\to X$ is given by
the fundamental cycle of $X'\times_X C$, since flatness over $X$ kills
higher $\operatorname{Tor}$ terms in the intersection product; in
particular, specializing a finite flat correspondence over $X\times\A^1$
to an endpoint is computed by ordinary base change
\cite[Lecture~1 and Appendix~17A]{MVW}.

To compute cycles over $\Spec B$, we descend the relevant
finite-presentation data---smooth $B$-schemes, finite locally free
morphisms, and prescribed isomorphisms---to a smooth integral affine
stage $S$ of $\Spec B$. A closed subscheme $C\subset X\times_S Y$ finite
and flat over $X$ then defines a correspondence via
$X\times_S Y\hookrightarrow X\times_k Y$, and for any transition map
$S'\to S$ the isomorphism $C\times_S S'\simeq(X\times_S S')\times_X C$
shows that the action on $P$ commutes with pullback. Below we write $B$
for $\OO(S)$ in such stagewise computations.

Write $M(X,Z)$ for either the kernel or the cokernel of
$P(X)\to P(X\setminus Z)$. Any finite correspondence from $X$ to $Y$
landing in $Y\setminus E$ over $X\setminus Z$ induces a map
$M(Y,E)\to M(X,Z)$; if it lands in $Y\setminus E$ over all of $X$, its
action factors through $P(Y\setminus E)\to P(X)$, so the induced map on
$M$ is zero.

\begin{proof}[Proof of Proposition~\ref{prop:line-excision}]
Since $D$ is a finite disjoint union of henselian local schemes, the
cofinality argument of Lemma~\ref{lem:excision} applied componentwise,
together with additivity of $P$ and exactness of filtered colimits, gives
\[
 M(W,W\times_L D)=\varinjlim_{(U,\tau)}M(U,E),
\]
where $(U,\tau)$ runs over the neighborhoods of $D$ as in
Lemma~\ref{lem:finite-flat}.

Given $(U,\tau)$, shrink $U$ around $E$ to obtain $q\colon U\to L$ as in
Lemma~\ref{lem:finite-flat}, and consider
\[
 M(L,D)\xrightarrow{\ \tau^*\ }M(U,E)
 \xrightarrow{\ q_*\ }M(L,D),
\]
where $q_*$ acts by the transposed graph of $q$ (restricting to
$q^{-1}(V)\subset U\setminus E$ before transferring to $V$). We will
find an open neighborhood $U_0\subset U$ of $E$ with $\sigma=q|_{U_0}$
and $\sigma^{-1}(D)=E$ such that
\[
 \sigma^*q_*a=a|_{U_0},\qquad q_*\tau^*b=b
 \qquad(a\in M(U,E),\ b\in M(L,D)).
\]
In the colimit, the second identity gives injectivity of restriction;
for surjectivity, $q_*(a-\tau^*q_*a)=0$ by the second identity, whence
$(a-\tau^*q_*a)|_{U_0}=0$ by the first.

\smallskip
\noindent\emph{The composite $\sigma^*q_*$.}
Since $q$ is \'etale along $E$ and $q|_E=\tau|_E$ maps $E$
isomorphically to $D$, the subscheme $E$ is open and closed in
$q^{-1}(D)$. In the affine scheme $U$, choose a principal open
neighborhood $U_0$ of $E$ avoiding both $q^{-1}(D)\setminus E$ and the
non-\'etale locus of $q$, so that $\sigma=q|_{U_0}$ is \'etale and
$\sigma^{-1}(D)=E$. In
\[
 U_0\times_{\sigma,L,q}U=\Delta(U_0)\amalg Z',
\]
the diagonal $\Delta(U_0)$ is open and closed, and the preimage of $E$
under the second projection is $E\times_D E=\Delta(E)$. Thus $Z'$ lands
in $U\setminus E$, so base change gives $\sigma^*q_*a=a|_{U_0}$.

\smallskip
\noindent\emph{The composite $q_*\tau^*$.}
This composite acts by the cycle $(q,\tau)_*[U]$ on $L\times_B L$, which
we deform into the diagonal plus a correspondence landing in $V$. Write
$T,Z$ for the coordinates on $L\times_B L$. With $A=\OO(U)$ viewed as a
finite locally free $B[T]$-module via $T=q$, the cycle $(q,\tau)_*[U]$
at our smooth integral stage is the divisor of the monic polynomial
\[
 \Phi(T,Z)=\det(Z-\tau\mid A).
\]
Indeed, over the function field $k(L)$ the reduced algebra
$A\otimes_{B[T]}k(L)$ is a product of fields, and each factor $J$
contributes the minimal polynomial of $\tau$ to the power
$[J:k(L)(\tau)]$, matching the pushforward multiplicity.

To restrict $\Phi$ to $L\times_B D$, set $R=B[T,Z]/(f(Z))$. Since
$E\xto D$ and $q|_E=\tau|_E$,
\[
 \operatorname{coker}\bigl(Z-\tau\colon A\otimes_{B[T]}R
 \longrightarrow A\otimes_{B[T]}R\bigr)
 \simeq A/f(\tau)A\simeq R/(Z-T).
\]
Comparing zeroth Fitting ideals gives $(\Phi)=(Z-T)$ in $R$. Since the
leading coefficient of $Z-T$ in $T$ is $-1$, the element $Z-T$ is a
nonzerodivisor in $R$ even for nonreduced $D$, so
$\Phi(T,Z)\equiv(Z-T)u\pmod{f(Z)}$ for some $u\in R^\times$.

\smallskip
\noindent\emph{The homotopy.}
We now deform $\Phi$ to vanish on the diagonal $Z=T$ while preserving
its class modulo $f(Z)$ (compare \cite[Lemmas~5.24 and~5.36]{BE} in the
framed setting). Setting $Z=T$ in the congruence gives
$f(T)\mid\Phi(T,T)$; put $c(T)=\Phi(T,T)/f(T)$ and
\[
 H_v(T,Z)=\bigl(1+(Z-T)f(Z)\bigr)\Phi(T,Z)-v f(Z)c(T).
\]
The factor $1+(Z-T)f(Z)$ equals $1$ both along $Z=T$ and modulo $f(Z)$,
and raises the degree in $Z$ strictly above $\deg f$. Consequently, $H_v$
is monic in $Z$ and defines a finite flat scheme over $L\times\A^1_v$
satisfying
\[
 H_v(T,T)=(1-v)\Phi(T,T),\qquad H_v(T,Z)\equiv(Z-T)u\pmod{f(Z)}.
\]
Over $V=L\setminus D$, the element $(Z-T)u$ is invertible in $R[1/f(T)]$
because $T-Z$ divides $f(T)-f(Z)=f(T)$ there; hence the family lands in
$V$ over $V\times\A^1_v$ and defines a homotopy of correspondences on
$(L,D)$.

At $v=0$, the extra factor $1+(Z-T)f(Z)$ is congruent to $1$ modulo
$f(Z)$, so its divisor lands in $V$. At $v=1$, we have $H_1(T,T)=0$, so
$H_1=(Z-T)G$ for a monic polynomial $G$; cancelling $Z-T$ in $R$ gives
$G\equiv u\pmod{f(Z)}$, so the divisor of $G$ also lands in $V$. Since
divisors of products add, the fibers at $v=0$ and $v=1$ act on $M(L,D)$
as $q_*\tau^*$ and $\mathrm{id}$, respectively, and $\A^1$-invariance of
$P$ yields $q_*\tau^*=\mathrm{id}$.
\end{proof}

\section{Proof of Theorem A}\label{sec:sheafification}

Let $P$ be an $\A^1$-invariant presheaf with transfers on $\Sm_k$ and put
$F=P_{\mathrm{Nis}}$. Using Proposition~\ref{prop:line-excision}, we
prove generic injectivity and $\A^1$-invariance of $F$, and then verify
\eqref{eq:pp} to apply Theorem~\ref{thm:criterion}.

Note first that $P(W)=F(W)$ for every essentially smooth henselian local
$k$-scheme $W$: any Nisnevich cover on which a section of $F$ lifts to
$P$, or on which two lifts in $P$ agree, admits a section over $W$ that
descends to some stage of a presentation of $W$.

\smallskip
\noindent\emph{Generic injectivity.}
We show that $F(X)\to F(k(X))$ is injective for every integral
$X\in\Sm_k$. Checking on Nisnevich stalks, it suffices to prove that
$P(W)\to P(k(W))$ is injective for $W=\Spec\OO^h_{X,x}$ of positive
dimension. By Lemma~\ref{lem:coordinates}, we may write
$W=\Spec B\{T\}$ with $B=K\{x_1,\ldots,x_e\}$ and $K=\kappa(x)$.

Suppose $a\in P(W)$ vanishes at the generic point of $W$. Arguing as in
the proof of Lemma~\ref{lem:puncture} (with $T$ in place of $y$ and no
variable $t$), we find a nonzero polynomial
$g\in K[x_1,\ldots,x_e,T]$ vanishing at the origin such that
$a|_{W[1/g]}=0$; after a coordinate change of the same form,
$g(0,\ldots,0,T)\neq 0$, and Hensel's lemma extracts a monic factor
$f\in B[T]$ of $g$ with $\overline f=T^m$ ($m>0$) and
$g/f\in\OO(W)^\times$. Then $D=V(f)\subset L=\A^1_{B,T}$ has the origin
as its only closed point, so $L_0^h=W$, and $a$ vanishes on
$W\setminus D=W[1/f]$. By Proposition~\ref{prop:line-excision}, $a$
extends to a section in $P(L)$ vanishing on $L\setminus D$. Since $D$
misses $T=1$, evaluating at $T=1$ and $\A^1$-invariance of $P$ show that
this section vanishes, so $a=0$.

\smallskip
\noindent\emph{$\A^1$-invariance of $F$.}
Let $p\colon\A^1_X\to X$ be the projection and $s\in F(\A^1_X)$. Working
componentwise, we may assume $X$ integral with $K=k(X)$, and put
$L=\A^1_K$. Since $F(K(T))=P(K(T))$, the generic stalk of $s$ is
represented by some $b\in P(V)$ on a nonempty open
$V\subset L\setminus\{0\}$.

Equip $D=L\setminus V$ with its reduced structure. Each component of
$W^\circ$ is the spectrum of a field containing $K(T)$, so
$P(W^\circ)=F(W^\circ)$ and the restrictions of $b$ and
$s|_W\in F(W)=P(W)$ to $W^\circ$ agree. By
Proposition~\ref{prop:line-excision}, $(b,s|_W)$ comes from
$c\in P(L)=P(K)$. Since $0\in D$, evaluating at $0$ gives
$c=(0^*s)|_K$, so $s$ and $p^*0^*s$ agree at the generic point of
$\A^1_X$, hence everywhere by generic injectivity.

\smallskip
\noindent\emph{Principal parts.}
By \cite[Theorem~13.1]{MVW}, the sheaf $F$ inherits transfers from $P$.
Since $F$ is now known to be $\A^1$-invariant, applying
Proposition~\ref{prop:line-excision} to $F$ itself and combining with
\eqref{eq:parts-local} yields, for every pair $(L,D)$ as in
Definition~\ref{def:pp},
\[
 F(L\setminus D)/F(L)\xto F(W\setminus D)/F(W)\xto H^1_D(L,F),
\]
whose composite is $\partial$. Thus \eqref{eq:pp} holds, and Theorem~A
follows from Theorem~\ref{thm:criterion}.\qed

\smallskip
\noindent\emph{Remark.}
Perfectness of $k$ entered our argument through
Lemma~\ref{lem:coordinates} and the existence of smooth models for
finitely generated extensions $K/k$. Over an arbitrary field,
generic injectivity and $\A^1$-invariance of $P_{\mathrm{Nis}}$ still
hold \cite[Theorems~22.2, 22.3 and Lemma~22.8]{MVW}, and Druzhinin
\cite[Theorem~7.5]{Dru} has established strict $\A^1$-invariance for the
Nisnevich sheafification of any $\A^1$-invariant quasi-stable linear
framed presheaf.


\begin{thebibliography}{10}

\bibitem{Bac}
T.~Bachmann,
\emph{Strongly $\A^1$-invariant sheaves (after F.~Morel)},
\href{https://arxiv.org/abs/2406.11526}{arXiv:2406.11526}, 2024.

\bibitem{BE}
T.~Bachmann and E.~Elmanto,
\emph{Notes on motivic infinite loop space theory},
Open Book Ser. \textbf{6} (2025), 1--62,
\href{https://arxiv.org/abs/1912.06530}{arXiv:1912.06530}.

\bibitem{Chen}
X.~Chen,
\emph{Logarithmic Suslin Rigidity and Comparisons of logarithmic motives},
\href{https://arxiv.org/abs/2611.39983}{arXiv:2611.39983}, 2026.

\bibitem{Deg}
F.~D\'eglise,
\emph{Modules homotopiques},
Doc. Math. \textbf{16} (2011), 411--455,
\href{https://doi.org/10.4171/DM/337}{doi:10.4171/DM/337}.

\bibitem{DHKY}
N.~Deshmukh, A.~Hogadi, G.~Kulkarni, and S.~Yadav,
\emph{Nisnevich local good compactifications},
Manuscripta Math. \textbf{172} (2023), 127--137.

\bibitem{Dru}
A.~Druzhinin,
\emph{Strict homotopy invariance via compactified homotopies and
correspondences, and fibres of essentially smooth schemes over
one-dimensional base schemes},
\href{https://arxiv.org/abs/2108.01006}{arXiv:2108.01006v5}, 2026.

\bibitem{MVW}
C.~Mazza, V.~Voevodsky, and C.~Weibel,
\emph{Lecture Notes on Motivic Cohomology},
Clay Math. Monogr., vol.~2, Amer. Math. Soc., Providence, RI, and
Clay Math. Inst., Cambridge, MA, 2006.

\bibitem{Mor}
F.~Morel,
\emph{$\A^1$-Algebraic Topology over a Field},
Lecture Notes in Math., vol.~2052, Springer, Heidelberg, 2012.

\bibitem{MV}
F.~Morel and V.~Voevodsky,
\emph{$\A^1$-homotopy theory of schemes},
Publ. Math. Inst. Hautes \'Etudes Sci. \textbf{90} (1999), 45--143.

\bibitem{Sai}
S.~Saito,
\emph{Purity of reciprocity sheaves},
Adv. Math. \textbf{366} (2020), 107067,
\href{https://arxiv.org/abs/1704.02442}{arXiv:1704.02442}.

\bibitem{Stacks}
The Stacks Project Authors,
\emph{The Stacks Project},
\url{https://stacks.math.columbia.edu/}.

\bibitem{Voe}
V.~Voevodsky,
\emph{Cohomological theory of presheaves with transfers},
in \emph{Cycles, Transfers, and Motivic Homology Theories},
Ann. of Math. Stud., vol.~143, Princeton Univ. Press, Princeton, NJ,
2000, pp.~87--137.

\bibitem{VoeDM}
V.~Voevodsky,
\emph{Triangulated categories of motives over a field},
in \emph{Cycles, Transfers, and Motivic Homology Theories},
Ann. of Math. Stud., vol.~143, Princeton Univ. Press, Princeton, NJ,
2000, pp.~188--238.

\end{thebibliography}
\end{document}